\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,microtype,booktabs}
\usepackage[a4paper,left=28mm,right=28mm,top=27mm,bottom=28mm,headheight=14pt]{geometry}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\usepackage[colorlinks=true,citecolor=citeblue,linkcolor=linkred,urlcolor=urlgreen,bookmarksnumbered=true,pdflang={en}]{hyperref}
\newtheorem{introtheorem}{Theorem}

\newtheorem{lemma}{Lemma}[section]
\newtheorem{prop}[lemma]{Proposition}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\C}{\mathbb C}

\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\pproof}[1]{\par\noindent\hyperref[#1]{\textit{Proof in Section~\ref*{#1}.}}}
\numberwithin{equation}{section}
\newcommand{\lcm}{\operatorname{lcm}}
\title[Denominators of Lefschetz inverses]{A local diagonal test and sharp denominators for Lefschetz inverses on products}
\author[S. Pineda Montoya]{Santiago Pineda Montoya}
\author[V. Men{\dj}u\v{s}i\'c]{Vedran Men{\dj}u\v{s}i\'c}
\date{2 January 2027}

\makeatletter
\def\@setauthors{\begingroup\normalfont\centering
  \begin{tabular}{@{}c@{\hspace{2.7em}}c@{}}
  \textsc{Santiago Pineda Montoya}&\textsc{Vedran Men{\dj}u\v{s}i\'c}\\[2pt]
  \small Colombia&\small Croatia
  \end{tabular}\par\nobreak\vspace{5pt}
  {\small\scshape Research manuscript\par}\endgroup}
\makeatother
\hypersetup{pdfauthor={Santiago Pineda Montoya and Vedran Menđušić},pdftitle={A local diagonal test and sharp denominators for Lefschetz inverses on products}}
\begin{document}
\begin{abstract}
We test algebraicity of unweighted Lefschetz lowering over a
local coefficient ring at a prime larger than the dimension.
One preimage on the square suffices, with positive weights depending
on the prime. Over finite fields one rank equality in a single
realization gives rational inverse correspondences common to all
coefficient primes away from the characteristic. For products we
give an explicit denominator for each inverse, in terms of divided
powers on the individual factors. Its universal factor is best
possible in each degree, already on products of curves. We obtain
bounds for kernels and cokernels of Lefschetz maps on the quotients
of integral Hodge or Tate classes by cycle classes.
\end{abstract}
\maketitle
\tableofcontents
\section{Introduction}
Let $X$ be a smooth projective geometrically connected variety of
dimension $d\ge1$, over $\C$ or a finite field. Put $Lx=h\cup x$
for an ample integral divisor $h$. We work on Betti cohomology
or geometric \'etale cohomology at $\ell$ different from the
characteristic. We retain the free quotient of integral cohomology
and work in its rationalization. Tate twists that make all
operators equivariant are suppressed. An operator is algebraic
over a ring of coefficients if it is induced on cohomology by
a cycle with those coefficients. Correspondences of degree $a$
have codimension $d+a$ on $X^2$ and raise cohomological degree by $2a$.

By hard Lefschetz (see \cite{Kl} for the formalism) the rational space is a sum of strings
$v,Lv,\ldots,L^m v$, with $v$ primitive of degree $d-m$.
Here primitive means killed by $L^{m+1}$. The unweighted lowering
$U$ sends $L^jv$ to $L^{j-1}v$ for $j>0$, and kills $v$. Write
$h_i$ for the pullbacks to $X^2$, $\Delta$ for the diagonal,
and $R=\Z_\ell$, using extension of scalars in the Betti case.
\begin{introtheorem}\label{diag}
Suppose $\ell>d$. Put $H=h_1+(\ell^2-1)h_2$. Then $U$ is
algebraic over $R$ if and only if there is an algebraic class
$C$ with coefficients in $R$ in codimension $d-1$ such that
\[
                    H^2 C=-2 h_1[\Delta].
\]
This equation is in rational cohomology. The assertion holds
over the base field and over its algebraic closure separately.
\end{introtheorem}
\pproof{local}

Spark \cite[Proposition 6.1]{Sp} relates numerical ranks to
cycle-class ranks. Alderliefste \cite[Theorem 1 and Corollary 2]{Al}
proves the critical square criterion, including a rational
one-class test for unequal weights. The recurrence in our proof
is his. The point here is a choice of target and weights for
which all interior coefficients are local units, including the
boundary $d=\ell-1$. Multiplication by $H$ on the diagonal
would introduce a factor divisible by $\ell$.
For a finite field let $V^q_\lambda(T)$ be the $\Q_\lambda$-span
of geometric cycle classes in codimension $q$ on $T$.
Let $\rho_q(T)$ be the rank of geometric cycles modulo numerical
equivalence over $\Q$. The letter $\lambda$ denotes a coefficient
prime, always different from the characteristic.
\begin{introtheorem}\label{common}
Suppose $T=X^2$ over a finite field and
$\dim V^{d+1}_{\lambda_0}(T)=\rho_{d+1}(T)$ for one $\lambda_0$.
Then for every $1\le r\le d$ there is a single rational
correspondence over the base field inducing
\[
 (L^r)^{-1}:H^{d+r}\longrightarrow H^{d-r}
\]
and zero in other degrees, simultaneously for every $\lambda$.
The same conclusion holds if rational inverse correspondences
are known in the one realization without the rank assumption.
\end{introtheorem}
\pproof{commonproof}

For a product $X=\prod_{a=1}^t X_a$ use the sum polarization.
Let $F_a$ be weighted lowering, with coefficient $j(m-j+1)$
on step $j$ of a string of length $m+1$. For any operator $G$
put $G^{(i)}=G^i/i!$, including $G^{(0)}=1$. Write
$\pi_{a,k}$ for projection to cohomological degree $k$.
A factor cost $D_a$ is a positive integer such that all operators
\[
 D_a L_a^{(i)}F_a^{(j)}\pi_{a,k}
 \quad(0\le i,j\le\dim X_a,\ 0\le k\le2\dim X_a)
\]
are induced by integral cycles. One may work at one prime
throughout, or use the same cycles in every realization.
\begin{introtheorem}\label{bound}
Let $d=\dim X$, $1\le r\le d$, $s_*=\lfloor(d-r)/2\rfloor$ and
\[
       N(d,r)=(r-1)!\,\lcm\{r,r+1,\ldots,r+s_*\}.
\]
An integral correspondence induces the inverse of $L^r$ on
$H^{d+r}$ multiplied by $N(d,r)\prod_a D_a$, and zero elsewhere.
The factor $N(d,r)$ is smallest possible for each $(d,r)$
among products with factor costs one. This is true even if
only preservation of the cohomology lattice in the indicated
degree is required. It holds prime by prime.
\end{introtheorem}
\pproof{product}

Wilson's diagonal form for subset incidence matrices \cite{Wi}
already determines the obstruction on the Boolean lattice.
We give a triangular proof so the lower bound and the general
upper bound use the same coefficients. The result concerns
the action of cycles. Lifting identities to Chow groups requires
further information, as illustrated by \cite{Pm}.
\begin{figure}[ht]
\centering
\begin{tikzpicture}[node distance=6mm and 7mm,
every node/.style={draw,rounded corners=2pt,align=center,
font=\small,text width=56mm,minimum height=11mm},
arr/.style={-{Stealth},thick,draw=black!65}]
\node (a) {Diagonal preimage\\with unit steps};
\node[thick,fill=black!6,right=of a] (c) {Local lowering\\Theorem~\ref{diag}};
\node[dashed,draw=citeblue,below=of a] (b) {Rank comparison \cite{Sp}\\over a finite field};
\node[thick,fill=black!6,below=of c] (d) {Rational inverses\\Theorem~\ref{common}};
\node[below=of b] (e) {Divided powers with\\a cost per factor};
\node[thick,fill=black!6,below=of d] (f) {Sharp multiplier\\Theorem~\ref{bound}};
\draw[arr](a)--(c);\draw[arr](b)--(d);\draw[arr](e)--(f);
\end{tikzpicture}
\caption{Three tests with separate hypotheses. The dashed box is an external method and heavy borders indicate conclusions. Rational inverses alone do not give the integral factor costs.}
\end{figure}
\section{A local diagonal test}\label{local}
\begin{lemma}\label{positions}
Over any subring of the coefficient field containing the integers,
the algebraicity of $U$ is equivalent to that of all inverses of
hard Lefschetz supported on their source degrees. In that case
all projections to individual string positions, grouped by
length, are algebraic over the same ring.
\end{lemma}
\begin{proof}
On a string $P=1-LU$ projects to the bottom and $Q=1-UL$
to the top. Thus $P U^m Q L^m P$ projects to the bottoms
of exactly the strings of length $m+1$. Conjugating this
expression on the left by $L^j$ and on the right by $U^j$
selects position $j$ of that length. An inverse in question
is $U^r$ applied after selecting degree $d+r$.
Conversely write $I_m$ for the supported inverse, $m>0$.
Then $I_m L^m$ and $L^m I_m$ give the degree projectors
in degrees $d-m,d+m$. Subtract their sum over $m$ from the
identity for the remaining projector. On degree $d-m$ the
bottom projector $P_m$ is $1-L I_{m+2} L^{m+1}$, using
zero for missing inverses. Indeed the expression kills
$L H^{d-m-2}$ and is identity on the primitive part.
Extend by zero using the degree projector. Now
$L^{j-1}P_m I_m L^{m-j}$ performs one downward step on
position $j$ in strings of length $m+1$, and is zero elsewhere.
To see the last assertion, shorter strings are killed by
$L^{m-j}$ on that degree and longer ones by $P_m$ after
inversion. Sum for $1\le j\le m\le d$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{diag}]
Put $b=\ell^2-1$. By hard Lefschetz on the square the preimage
is unique. Multiplication of a kernel $A$ by $H$ gives
$AL+bLA$ by the projection formula. On a string put
$C L^jv=c_j L^{j-1}v$ with the bottom sent to zero. For
$N=m+1$ it suffices to solve
\[
 c_{j+1}+2b c_j+b^2 c_{j-1}=-2\quad (1\le j<N),
 \qquad c_0=c_N=0 .
\]
Indeed the resulting stringwise map solves the full equation,
so no algebraic splitting has been assumed. The determinant
of this tridiagonal matrix of size $m$ is $N b^m$, by expansion
along the last row and induction from $1,2b$.
At $b=-1$ the solution is $a_j=j(N-j)$. Substitution of $a$
at our chosen $b$ gives error in $\ell^2 R$. Write $M$ for the tridiagonal matrix and $a$ for the column of the $a_j$. Then $M(c-a)$ has entries in $\ell^2 R$. Multiplication by the integral adjugate gives $\det(M)(c-a)\in\ell^2 R^m$. Since $b$ is a unit and $1<N\le d+1\le\ell$, this gives $c_j-a_j\in\ell R$, including when $N=\ell$.
Each $a_j$ is a unit because both factors lie between $1$
and $d$. This proves integrality and invertibility of every
interior step, also when $(d,\ell)=(1,2)$.

If $U$ is algebraic use Lemma~\ref{positions} to realize $C$.
In the reverse direction put $f(z)=\prod_c(1-z/c)$, taking
all interior values from the finitely many strings. Then
$g(z)=(1-f(z))/z$ belongs to $R[z]$. The operator
$g(CL)C$ equals $U$, since after $C$ acts the eigenvalue
of $CL$ is the step just used. All operations preserve the
chosen field of definition.
\end{proof}
\begin{prop}[Exact intersection test]\label{smith}
Assume the algebraic spaces on the square in codimensions
$d-1,d+1$ pair nondegenerately over $\Q_\ell$ over the chosen
field of definition. Choose a basis $u_i$ of the actual
$R$-image in codimension $d-1$ modulo torsion. Put
\[
 A_{ij}=\deg(u_i H^2 u_j),\qquad
 y_i=-2\deg(u_i h_1[\Delta]).
\]
The ideal of multipliers making $C$ algebraic over $R$ is
$\operatorname{Ann}_R([y]\in\operatorname{coker}A)$.
If $P A Q=\operatorname{diag}(\ell^{a_i})$ with $P,Q$
invertible over $R$, its valuation is
$\max(\{0\}\cup\{a_i-v_\ell((Py)_i)\}_i)$, with $v_\ell(0)=+\infty$.
For $\ell>d$ vanishing of this valuation tests Theorem~\ref{diag}.
\end{prop}
\begin{proof}
Injectivity of $H^2$ and nondegeneracy give an isomorphism of
the two rational algebraic spaces. Pairing against every $u_i$
detects equality in the upper one. Thus a multiplier $a$
works exactly when $Ax=ay$ is soluble over $R$. Diagonalize.
\end{proof}
A list only known to span rationally gives a sufficient test.
Replacing an integral generator by $\ell$ times it preserves
the rank and can increase the measured cost.

\section{Changing coefficient primes}\label{commonproof}
\begin{proof}[Proof of Theorem~\ref{common}]
Take bases of the complementary numerical groups on the square,
represented by rational cycles. Their intersection matrix is
invertible by the definition of numerical equivalence. If
the asserted ranks agree, the upper list is a basis after
scalar extension for the span of all upper classes. Pairing a
numerically trivial upper cycle with the lower list shows its
class vanishes. This is the argument of \cite[Proposition 6.1]{Sp}.
In particular the space of rational cycle classes in the upper
degree has rational dimension $\rho_{d+1}$. The lower one has at
least this dimension. Hard Lefschetz on the square makes $H^2$
injective on the lower one, so it is onto the upper one. Here we
may take any positive integral weights. Choosing $b$ from
Theorem~\ref{diag} with an auxiliary integer prime larger than
$d$ ensures that the steps are nonzero rational numbers.
The same polynomial argument over $\Q$ and Lemma~\ref{positions}
supply rational cycles for all inverses.

A geometric rational cycle is defined over some finite extension.
The inverse operator is fixed by Galois with the prescribed twist,
so averaging the cycle by transfer divided by the extension degree
gives the same inverse over the ground field at $\lambda_0$.
Only rational coefficients are asserted here.
Use the common rational degree projectors of Katz--Messing
\cite{KM}. The characteristic polynomials of Frobenius in
different degrees are coprime over $\Q$ by weights, independent
of $\lambda$, and have the same degrees in all realizations.
Chinese remaindering gives polynomials in Frobenius acting as
the projectors, without a semisimplicity assumption. Sandwich a
chosen cycle for the inverse between the degree projectors to
obtain $A_r$ from degree $d+r$ to degree $d-r$. Let $B=L^r A_r$
on degree $d+r$ of dimension $b_r$. If $b_r=0$ take the zero
correspondence.

For each $1\le j\le b_r$, $\Tr B^j$ is the signed intersection
of the supported correspondence with the diagonal by the trace
formula. It is consequently the same rational number at every
prime. At $\lambda_0$ it equals $b_r$. Newton identities give
characteristic polynomial $(z-1)^{b_r}$ at every prime. Hence,
on that degree, a common inverse is represented by
\[
 A_r\sum_{j=0}^{b_r-1}(\pi_{d+r}-L^r A_r)^j\pi_{d+r}.
\]
Its composition on the left with $L^r$ telescopes to the identity
by Cayley--Hamilton. This constructs a corrected cycle and does
not infer equality of individual cycle classes from equality of
traces. In particular we need no conjecture on numerical
equivalence at the target primes.
\end{proof}

\begin{prop}\label{commoncost}
Under the hypotheses of Theorem~\ref{common} a single positive
integer $D_X$ serves as a factor cost at every coefficient prime,
over the base field and over all its extensions.
\end{prop}
\begin{proof}
Apply Lemma~\ref{positions} to the corrected cycles. Weighted
lowering is obtained by multiplying the individual steps by
$j(m-j+1)$. Clear denominators in the resulting finite list
of rational correspondences for the factor operators. All
operations commute with base change.
\end{proof}

\section{The optimal product multiplier}\label{product}
\begin{lemma}[An inverse by divided powers]\label{divide}
Write $F$ for weighted lowering on the product. On $H^{d+r}$,
\begin{equation}\label{inv}
       (L^r)^{-1}=\sum_{i=0}^{s_*}
     \frac{(-1)^i}{(r-1)!(r+i)}L^{(i)}F^{(r+i)} .
\end{equation}
\end{lemma}
\begin{proof}
A string contributing to this degree has $m=r+2s$ with
$0\le s\le s_*$. Write $v_j=L^{(j)}v$. The input is $v_{s+r}$,
and $L^r v_s=(s+r)!v_{s+r}/s!$. The formula for $F$ gives
\[
 L^{(i)}F^{(r+i)}v_{s+r}
   =\binom{s+r+i}{s}\binom{s}{i} v_s
\]
for $i\le s$, with zero otherwise. The polynomial
$\binom{s+x}{s}-1$ vanishes at zero. Dividing by $x$ gives
degree less than $s$ (zero polynomial for $s=0$). Its $s$th
finite difference therefore vanishes, giving
\[
 \sum_{i=0}^s\frac{(-1)^i}{r+i}\binom{s}{i}\binom{s+r+i}{s}
 =\int_0^1 x^{r-1}(1-x)^s\,dx
 =\frac{(r-1)!s!}{(r+s)!}.
\]
The first equality follows by binomial expansion after removing
the polynomial, the last by integration by parts. Divide by
$(r-1)!$ to obtain the desired scalar.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{bound}]
By K\"unneth over the coefficient field, $L=\sum_a L_a$.
Likewise $F=\sum_a F_a$. Indeed on a single string the commutator
$[F,L]$ acts in degree $k$ by $d-k$. The sum of the $F_a$
has the same commutator and degree. Such an operator is unique:
the difference commutes with $L$ and sends a primitive vector
in degree $d-m$ to a vector killed by $L^{m+1}$ in degree
$d-m-2$. Injectivity of $L^{m+2}$ there forces it to vanish.
Primitive vectors and their translates span.

Expand each divided power of a sum by the multinomial formula.
The operators on different factors commute. After inserting
$\pi_{d+r}=\sum_{\sum k_a=d+r}\bigotimes_a\pi_{a,k_a}$ on
the right, each term of \eqref{inv} apart from its displayed
scalar is a sum with coefficients one of exterior products
of the prescribed factor operators. Multiplying by $\prod_a D_a$
clears these costs once in each term. The scalar denominators
are cleared by $N(d,r)$. All identities are in the rationalization,
so no integral splitting of the product cohomology was used.

For optimality first take $d=r+2s$ and $X=(\mathbb P^1)^d$
with its degree-one polarizations. Every factor has cost one
by the point and fundamental classes. A basis vector is specified
by the subset of positions occupied by the point class. The
operator $F^{(k)}$ deletes a $k$-subset and sums, and $L^{(i)}$
inserts an $i$-subset and sums. For input $A$ of size $r+s$
and output $B$ of size $s$, the matrix entry of
$L^{(i)}F^{(r+i)}$ counts the possible surviving sets. It equals
$\binom{|A\cap B|}{s-i}$. Every intersection size from zero
to $s$ occurs. The matrix $(\binom{t}{j})_{0\le t,j\le s}$
is unit lower triangular. Hence integrality of all entries
of a multiple of the inverse forces integrality of every
correspondingly scaled coefficient in \eqref{inv}. This proves
the exact lower bound over $\Z$ and every $\Z_\ell$.

When $d-r$ is odd take the preceding example of dimension
$d-1$ times an elliptic curve with the origin as polarization.
Its degree projectors come from the origin and diagonal,
and its middle cohomology is killed by $L,F$. Restrict to
the integral direct summand with a fixed basis vector of this
middle cohomology. The previous inverse occurs unchanged.
\end{proof}

\begin{prop}\label{uniform}
One multiplier $d!\prod_a D_a$ works for every $r$ at once.
The factorial cannot be replaced by any integer missing a
prime power of $d!$, even with every cost one.
\end{prop}
\begin{proof}
Each $(r-1)!(r+i)$ divides $(r+i)!$ and $r+i\le d$.
At $r=d$, the top power of the sum polarization on
$(\mathbb P^1)^d$ has degree $d!$.
\end{proof}

For $d=6$ the successive numbers $N(6,r)$ are
$6,12,24,120,120,720$ for $r=1,\ldots,6$.
For example $L^2$ on degree four of $(\mathbb P^1)^6$
requires a factor of $12$ for its inverse. All Hodge and
Tate classes there are integral combinations of products of
point classes. Thus this cost is independent of any failure
of integral cycle generation.
\section{Geometric inputs and cycle quotients}
\begin{prop}\label{surface}
Assume there is a zero-cycle $o$ of degree one.
\begin{enumerate}
\item For a curve with polarization of degree $a$ the least factor
cost is $a$.
\item For a surface with vanishing odd rational cohomology and
$h^2=2g$ in degree, $g$ a positive integer, the least factor cost
is $g$. In particular this covers polarized K3 surfaces.
\item For a smooth hypersurface of dimension $m$ and degree $a$
with the hyperplane polarization, $m!a$ is a factor cost.
\end{enumerate}
Costs are over the field of definition of the cycles, modulo
torsion. Local minimality in the first two assertions means
minimal valuation.
\end{prop}
\begin{proof}
On a curve the projectors are supplied by $o$ and the diagonal.
On the two endpoints $L(1)=a[o]$, $F([o])=1/a$, while both
kill the middle degree. This gives sufficiency by exterior
products and necessity by the entry $1/a$.

On the surface use the same degree projectors. On $H^2$ the
map $F$ is $x\mapsto (h,x)/g$ and $F([o])=h/g$.
Thus $F^{(2)}([o])=1/g$, while $L^{(2)}$ sends $1$ to
$g[o]$. Each map is represented with the indicated coefficients
by exterior products or the diagonal multiplied by a divisor.
All divided raising operators are integral and multiplying by
$g$ clears the lowering operators. The $1/g$ entry is necessary.

On the hypersurface weak Lefschetz and duality leave only middle
primitive cohomology outside the span of the powers of $h$.
On this span the operator sending $h^u$ to $h^v$ and killing
the other basis positions and middle primitive part is realized
by $h^{m-u}\times h^v$ divided by $a$. On the primitive part
the only nonzero operation needed is the identity, furnished by
subtracting the sum of the degree-diagonal operators from the
diagonal. In the ordinary power basis the coefficient of
$F^{(j)}$ at $h^u$ is
$\binom uj\prod_{b=1}^j(m-u+b)$ for $j\le u$.
Raising contributes a denominator $i!$ at most. Thus the
matrix-unit description costs $a$ once and $m!$ clears
every remaining denominator.
\end{proof}

The zero-cycle exists over $\C$, and over finite fields one
may take an integral combination of traces of points over
consecutive large extensions, by the Lang--Weil estimate \cite{LW}.
In cohomology of a smooth quintic threefold the above bound
gives $30$ per factor, also in the Dwork pencil at smooth
parameters. Singular quotients and their resolutions need
additional arguments.

For even degree $2c$ let $Z^c$ denote the group of integral
Hodge classes modulo the classes of integral cycles over $\C$,
or the $\Z_\ell$-module of Galois invariants in twisted integral
cohomology modulo classes of cycles with $\Z_\ell$ coefficients
over the chosen finite field. In both cases take cohomology
modulo torsion before forming the quotient.
\begin{prop}\label{quot}
If $d-r=2c$, both kernel and cokernel of
\[
           L^r:Z^c\longrightarrow Z^{c+r}
\]
are annihilated by $N(d,r)\prod_a D_a$. Over finite fields the
same assertion holds over every finite extension if the costs
use cycles over the ground field.
\end{prop}
\begin{proof}
The correspondence in Theorem~\ref{bound} acts on the indicated
groups. It respects Hodge type with its degree shift or Galois
invariance with its twist, and acts on cycles by composition.
Both compositions are multiplication by the displayed integer.
\end{proof}

For a finite list of polarized varieties satisfying
Theorem~\ref{common}, each possibly at its own coefficient prime,
one can take $D$ the least common multiple of the factor costs
from Proposition~\ref{commoncost}. On every mixed product of
$t$ members the bound is then $N(d,r)D^t$ for all coefficient
primes and all finite extensions. This conclusion compares
two degrees. It does not prove that either quotient vanishes.
In particular a cycle needed in the middle degree cannot be
constructed solely by inverting hard Lefschetz.
\section{Numerical lattices and a conditional consequence}
Let $Y$ be any mixed product of varieties satisfying
Theorem~\ref{common}, of dimension $n$, over a finite field.
Fix a coefficient prime $\lambda$. Write $A^c$ for integral
geometric cycles modulo numerical equivalence in codimension $c$.
Assume the following sign assertion on $Y$. For every rational
cycle with nonzero primitive class $z$ of degree $2b\le n$,
\[
              (-1)^b\deg(z^2 h^{n-2b})>0 .
\]
This is the assertion of Chen \cite[Theorem 1.3]{Ch}, which
uses the arithmetic tensor curve comparison results. We state
the dependence explicitly and do not certify those inputs.

\begin{prop}\label{positive}
Under this sign assumption, numerical and $\lambda$-adic
homological equivalence agree on rational cycles in every
codimension of $Y$. Moreover the geometric cycle image on
cohomology modulo torsion, with $\Z_\lambda$ coefficients,
is canonically $A^c\otimes\Z_\lambda$.
\end{prop}
\begin{proof}
Theorem~\ref{bound} and Lemma~\ref{positions} give rational
algebraic primitive projections and lowering in each string.
For a rational cycle of nonzero class, extract a nonzero primitive
component by these operations. Each is induced by rational
correspondences, hence takes numerically trivial cycles to
numerically trivial cycles by the projection formula. Such a
primitive component would have zero signed self-intersection,
contrary to the assumption. The other implication follows from
compatibility of cycle classes with intersection.

The numerical pairings have finite rank since every nonzero
minor stays nonzero in cohomology. Pairing against a finite
complementary rational basis represented by integral cycles
embeds $A^c$ into a finite free abelian group. A basis of $A^c$
stays independent over $\Q_\lambda$ by a nonzero intersection
minor. The map to cohomology modulo torsion is well-defined
by the rational equivalence-of-relations just proved. It is
therefore injective after completion and its image is exactly
the indicated cycle image.
\end{proof}

\begin{prop}[Two complementary indices]\label{index23}
Suppose also that the geometric Tate spaces in degrees $2c$
and $2n-2c$ are spanned over $\Q_\lambda$ by cycle classes.
Let $T,T'$ be their intersections with the respective free
cohomology lattices, with twists, and put $I,I'$ for the two
integral geometric cycle images. For square pairing matrices
$B$ on bases of $A^c,A^{n-c}$ and $P$ on bases of $T,T'$,
\[
 \operatorname{length}(T/I)+\operatorname{length}(T'/I')
        = v_\lambda(\det B)-v_\lambda(\det P).
\]
Lengths are over $\Z_\lambda$. Equality of the valuations
tests both surjections at once. In middle degree either length
is half the difference.
\end{prop}
\begin{proof}
The geometric Tate spaces are unions of invariants over finite
extensions. Rational spanning and Proposition~\ref{positive}
give full-rank inclusions in the two degrees. The numerical
pairing is nondegenerate over $\Q$, hence $\det P\ne0$.
For inclusion matrices $M,M'$ in the chosen bases,
$B=M^{\mathsf T} P M'$. Take valuations and use Smith form.
\end{proof}

The formula needs actual numerical bases or certified indices for
the chosen cycles. It measures the geometric quotient. Over a
specified field the same calculation requires the lattices of
cycles over that field. A fixed geometric class need not come
with a cycle over its field of invariance. The determinant
comparison is elementary and no priority is claimed for it.
\section{Code and reproducibility}
The accompanying \texttt{verify.py} uses Python 3.10 or newer
with no external dependencies. It checks the scalar identity
and exact denominators for all $r+2s\le97$ ($2{,}401$ cases),
$68{,}557$ local steps at primes through $127$, and $91{,}054$
entries of Boolean matrix products up to dimension ten.
The last test forms the product with the actual inclusion map.

The program \texttt{ladder.cu} was compiled with CUDA 12.9
using \texttt{nvcc -O3 -arch=sm\_86 ladder.cu -o ladder} and
run on an NVIDIA GeForce RTX 3050 6GB Laptop GPU. For each of
$65{,}521$, $65{,}519$, $65{,}497$ it checks all $1{,}049{,}600$
pairs $r\ge1$, $s\ge0$, $r+2s\le2048$. The summation uses
$358{,}963{,}200$ terms per prime. All factorial arguments are
smaller than the moduli and products of two reduced residues
fit unsigned 32-bit integers. There were no mismatches.
The CPU computes rolling checksums from the factorial quotient
independently of the device summation. Outputs are in
\texttt{cpu.txt} and \texttt{gpu.txt}. These checks do not
enter the proofs or test existence of geometric cycles.

The paper and its reproducibility supplement are archived together
at Zenodo \cite{archive}, DOI \href{https://doi.org/10.5281/zenodo.25908711}{10.5281/zenodo.25908711}. The supplement
includes the programs, reference outputs and instructions for
running the checks in a clean working directory.

\section*{Provenance statement}
OpenAI ChatGPT and Codex assisted with the mathematical arguments, writing and computational checks. The rational square criterion and the incidence matrix results cited above precede this work. The arguments are presented for independent review. No formal verification is claimed.


\begin{thebibliography}{9}
\bibitem{Kl} S.~L. Kleiman, \emph{Algebraic cycles and the Weil conjectures}, in Dix expos\'es sur la cohomologie des sch\'emas, North-Holland, 1968, 359--386.
\bibitem{Sp} L.~Spark, \emph{Algebraic correspondences and positivity in Grothendieck's standard conjectures}, \href{https://doi.org/10.5281/zenodo.24363901}{Zenodo 24363901}, v1, 2026.
\bibitem{Al} F.~Alderliefste, \emph{The Lefschetz standard conjecture is equivalent to critical surjectivity on algebraic classes of the Segre square}, \href{https://hexagonmath.org/2612.04457v2}{Hexagon 2612.04457v2}, 2026.
\bibitem{Wi} R.~M. Wilson, \emph{A diagonal form for the incidence matrices of $t$-subsets vs.\ $k$-subsets}, European J. Combin. \textbf{11} (1990), 609--615.
\bibitem{Pm} S.~Pineda Montoya, \emph{Chow--Lefschetz projectors}, \href{https://hexagonmath.org/2612.13605v1}{Hexagon 2612.13605v1}, 2026.
\bibitem{KM} N.~M. Katz and W.~Messing, \emph{Some consequences of the Riemann hypothesis for varieties over finite fields}, Invent. Math. \textbf{23} (1974), 73--77.
\bibitem{LW} S.~Lang and A.~Weil, \emph{Number of points of varieties in finite fields}, Amer. J. Math. \textbf{76} (1954), 819--827.
\bibitem{Ch} S.~Chen, \emph{The Hodge standard conjecture for rational cycle classes}, \href{https://hexagonmath.org/2701.00496v1}{Hexagon 2701.00496v1}, 2027.
\bibitem{archive} S.~Pineda Montoya and V.~Men{\dj}u\v{s}i\'c,
\emph{A local diagonal test and sharp denominators for Lefschetz inverses on products}, preprint and reproducibility supplement,
Zenodo (2027), \href{https://doi.org/10.5281/zenodo.25908711}{10.5281/zenodo.25908711}.
\end{thebibliography}
\end{document}